\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,microtype}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\hypersetup{pdftitle={Sparse powers and multilinear lifts for read-once oblivious algebraic branching programs},pdfauthor={Zirun Nie},pdflang={en}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}

\newcommand{\Z}{\mathbb Z}
\newcommand{\1}{\mathbf 1}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}

\newcommand{\supp}{\operatorname{supp}}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\tsp}{\tau}

\newcommand{\CT}{\operatorname{CT}}
\newcommand{\ind}{\operatorname{ideg}}

\begin{document}
\begin{center}
{\fontsize{18bp}{22bp}\selectfont\bfseries Sparse powers and multilinear lifts for\\
read-once oblivious algebraic branching programs\par}
\vspace{3pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 1.0, 3 January 2027
\end{center}

\noindent\textbf{Abstract.}
We construct homogeneous integer polynomials that require
superpolynomial width in every variable order of a read-once
oblivious algebraic branching program, yet have polynomially many
terms in each fixed power from the square onward. This answers
the exact-root question of Andrews,
Armand, Dwivedi, Hansen, Limaye, Srinivasan and Tavenas. The separation
holds for arbitrarily slowly growing individual degree $d$. In a range
of small $d$, even a sum of $\Omega(\log d)$ programs in different
orders needs total width $n^{\Omega(\sqrt{\log d})}$. We obtain the
degree bound by quantifying a construction of Korsky with an orthogonal
array of signs and a capped quadratic potential. We also answer a question
of Hu and van Melkebeek on lifting sparsity to width. For $r\ge3$
inputs the minimum degree of a fixed monomial substitution that works
in all degrees is $r+1$, attained by multilinear monomials.

\section{Sparse powers and exact lifts}\label{sec:intro}

Write $\tsp(f)$ for the number of monomials of a polynomial with
nonzero coefficient, and $\ind(f)$ for its largest degree in any
one variable. A read-once oblivious algebraic branching program
(roABP) in the order $\pi$ computes a product
\[
 M_1(x_{\pi(1)})\cdots M_n(x_{\pi(n)})
\]
of univariate polynomial matrices with outside dimensions one.
Its width is the largest matrix dimension. Let $W_t(f)$ be the
minimum sum of widths of at most $t$ such programs adding to $f$,
with no agreement required between their orders. We use formal
polynomial identities. A sum of $s$ monomials gives width at most
$s$ in any order by taking one path for each monomial.

Andrews et al.~\cite[Section~6, p.~9:17]{A} ask whether a power can
be easy for roABPs while its exact root is hard. A qualitative route
to an affirmative answer is implicit in two subsequent results.
Hu and van Melkebeek~\cite[Theorem~1]{HV} convert sparsity into
width, and Korsky~\cite[Theorem~1.2]{K} constructs dense univariate
polynomials whose fixed higher powers all have subpolynomial
sparsity. For example, replacing $x$ by $uv$ in a dense
univariate polynomial gives a diagonal coefficient matrix with one
nonzero entry for every degree. This retains the high individual
degree of the original polynomial. We work before the univariate
substitution, control the individual degrees, and obtain lower
bounds that persist when the order can vary across summands.

For an integer $K\ge3$ set
\begin{equation}\label{eq:parameters}
 b=2^{\lceil\log_2(K+1)\rceil},\qquad D=K^2,\qquad
 r=r(K)=D b^{D-1}.
\end{equation}
Unless a base is indicated, logarithms are natural. All implied
constants in the first theorem are absolute.

\begin{theorem}\label{thm:main}
For sufficiently large $n$ and every $K\ge3$ with $r(K)\le\log_2 n$
there is a homogeneous $n$-variate integer polynomial $g$ such that
\[
 \ind(g)\le 2^{5K^2},\qquad
 \tsp(g^j)\le n^{O(j)}\quad(j\ge2),\qquad
 W_{K^2}(g)\ge n^{\Omega(K)}.
\]
All variables occur. The lower bound holds over every field of
characteristic zero. For fixed $j\ge2$ the sparse list of $g^j$,
including its integer coefficients, is computable deterministically
in time polynomial in $n$.
\end{theorem}

Indeed, $\log r(K)=\Theta(K^2\log K)$. At the largest admissible
$K$ the individual degree is $(\log n)^{o(1)}$ and the exponent
in the width bound is of order at least
$\sqrt{\log\log n/\log\log\log n}$. Given any smaller degree
budget $d\to\infty$, take $K=\lfloor\sqrt{(\log_2 d)/5}\rfloor$
whenever this is smaller. This gives the stated bounds in terms
of $d$. Every other polynomial $j$th root of $g^j$ over a
characteristic-zero field is a scalar multiple of $g$, as is
seen by factoring the difference of two $j$th powers over an
algebraic closure.

The same argument gives a rate in the simultaneous part of
Korsky's theorem. We call a univariate polynomial of degree $d$
dense if all $d+1$ coefficients are nonzero.
\begin{theorem}\label{thm:dense}
For each sufficiently large $d$ there is a dense $f_d\in\Z[x]$
of degree $d$ for which, simultaneously for all $j\ge2$,
\[
 \log\tsp(f_d^j)\le Cj\log d\,
 \sqrt{\frac{\log\log\log d}{\log\log d}}
\]
with an absolute constant $C$.
\end{theorem}

For one prescribed power, Korsky~\cite[Theorem~1.1]{K} gives the
stronger univariate bound $\log\tsp(f_d^j)=O_j((\log d)^{2/3})$.
Using his construction for that setting, we can allow many more
orders in the sum. Here the individual degree may be polynomial
in $n$.
\begin{theorem}\label{thm:onesum}
For each fixed $k\ge2$ and sufficiently large $n$ there is a
homogeneous $n$-variate $G\in\Z[\mathbf x]$ of polynomial degree
with $\tsp(G^k)\le n^{O_k(1)}$ and
\[
 W_{\lfloor\log_2(n/(2\sqrt{\log_2 n}))\rfloor}(G)
   \ge n^{\Omega(\sqrt{\log n})},\qquad
 W_{\lfloor\exp(c(\log n)^{1/4})\rfloor}(G)
   \ge n^{\Omega((\log n)^{1/8})}
\]
over characteristic zero, for some absolute $c>0$. The sparse
power is computable in deterministic polynomial time.
\end{theorem}

We begin with a different question about the lift itself. Andrews
et al.~\cite[Section~6]{A} asked for a general lift. Hu and van
Melkebeek~\cite[Theorem~1]{HV} solved this with $2r$ output variables
and degree $O(rd(r+d))$ on inputs of degree $d$. They ask
in~\cite[Section~4, p.~64:8]{HV} whether each substituted monomial
can be multilinear. We determine the optimal degree when one fixed
substitution must work at every input degree.

\begin{theorem}\label{thm:binary}
For every $r\ge1$ there are multilinear monomials $m_1,\ldots,m_r$
such that for every field and every nonzero $f$ in $r$ variables,
$f(m_1,\ldots,m_r)$ has sparsity $\tsp(f)$ and minimum width
$\tsp(f)$ in each order. The least possible value of
$\max_i\deg m_i$ is $r+1$ for $r\ne2$ and $4$ for $r=2$, even
allowing arbitrary monomials.
\end{theorem}

Section~\ref{sec:binary} proves this by looking at two simultaneous
collisions. Section~\ref{sec:length} treats the number of variables,
including the case of bounded input degrees. Sections~\ref{sec:variance}
and~\ref{sec:sim} give the sparse powers. To handle several orders
at once, Section~\ref{sec:many} replaces the two-collision argument
by recovery of most coordinates from a small fraction of the rows.
Section~\ref{sec:one} proves Theorem~\ref{thm:onesum} by projecting
to a tensor of full rank at each balanced cut.

\section{Two simultaneous collisions}\label{sec:binary}

For a matrix $M\in\Z_{\ge0}^{a\times r}$ the substitution
$x_j\mapsto \prod_i z_i^{M_{ij}}$ sends the exponent column
$\alpha$ to $M\alpha$. We call this an \emph{exact lift} on a set
$E\subseteq\Z_{\ge0}^r$ if it preserves sparsity and gives minimum
width equal to the input sparsity in every order for every nonzero
polynomial supported on $E$. Call a set of rows determining on
$E$ if the corresponding map of exponents is injective on $E$.
Positions of repeated rows are counted separately.

For example, the seven nonempty subsets of three inputs give the
substitution
\[
 x_1\mapsto z_1z_{12}z_{13}z_{123},\quad
 x_2\mapsto z_2z_{12}z_{23}z_{123},\quad
 x_3\mapsto z_3z_{13}z_{23}z_{123}.
\]
The four positions containing input $1$ suffice to recover
all three exponents. The other three positions miss input $1$. A useful
cut may thus depend on the order. We need a criterion that finds
such a cut without imposing a prescribed size on either side.

For a cut of a variable order, the coefficient matrix has rows
indexed by monomials before the cut, columns indexed by monomials
after the cut, and entries the coefficients of the products.
The minimum width in the order is the maximum rank at a cut
\cite[Lemma~6]{HV}. For the lower bound one cuts the matrix
product into a row and a column of polynomials. For the converse,
at each cut take a basis for the space of suffix polynomials
obtained by taking coefficients in all prefix variables. Expanding
a basis element in the next variable gives coefficients in the next
suffix space. The resulting transition matrices, with bases $f$
and $1$ at the ends, give the required product.

\begin{proposition}\label{pr:two}
For $E$ of size at least two, the following are equivalent.
\begin{enumerate}
\item[(i)] $M$ gives an exact lift on $E$ over one field.
\item[(ii)] For each $u,v\in(E-E)\setminus\{0\}$,
\begin{equation}\label{eq:two}
 |\supp(Mu)\cap\supp(Mv)|\ge2.
\end{equation}
\item[(iii)] In every order of the rows there is a cut with both
sides determining on $E$.
\end{enumerate}
Each of the conditions gives an exact lift over every field.
\end{proposition}

\begin{proof}
If (ii) fails, put all rows killing $u$ first, then the at most
one row killing neither vector, and then the remaining rows, which
kill $v$. At every cut either the prefix kills $u$ or the suffix
kills $v$. Take a polynomial having coefficient one on the union
of the two pairs of exponents defining the differences. If it has
$s$ terms, the coefficient matrix at every cut has at most $s-1$
possible rows or at most $s-1$ possible columns with nonzero
entries. This contradicts (i), even when the two pairs coincide.

Now assume (ii). The full row set is determining by taking $u=v$.
In a given order take the shortest determining prefix. Some
nonzero difference $u$ vanishes on this prefix with its last row
removed. If the suffix after that row killed any nonzero difference
$v$, the two supports could meet only on the last row of the prefix.
This proves (iii). At the cut in (iii) the terms have distinct row
indices and distinct column indices, so the rank is the number of
terms. This proves the remaining assertions.
\end{proof}

For all degrees at once, the nonzero differences are all nonzero
integer vectors. Equivalently one may use all nonzero rational
vectors by clearing denominators. No reduction of the exponent
matrix modulo the characteristic of the coefficient field is
involved. In this setting the determining sets are precisely the
sets of rows spanning $\Q^r$.

\begin{proof}[Proof of Theorem~\ref{thm:binary}]
For every $u\ne0$, the rows in $\supp(Mu)$ must span $\Q^r$
even after any one of them is deleted. Otherwise some $v\ne0$
annihilates all the remaining rows, contradicting~\eqref{eq:two}.
Taking $u$ to be a coordinate vector shows that every column has
at least $r+1$ nonzero entries, proving the degree lower bound.

For $r\ge3$ let the rows be the indicators of all singletons,
all pairs, and the full set $[r]$. Each column has $r+1$ ones.
To check~\eqref{eq:two}, take nonzero $u,v$, with supports $U,V$.
If they meet at least twice, two singletons suffice. If they are
disjoint, the $|U||V|$ cross pairs work, and when both are
singletons the full set works as well.

Suppose $U\cap V=\{i\}$. One row is the singleton at $i$. If no
pair works, for each $j\ne i$ the ordered pair $(u_j,v_j)$ is
either $(-u_i,0)$ or $(0,-v_i)$. The two types cannot coexist,
since choosing one index of each type would give a working pair.
Thus the two sums on the full set are $u_i,(2-r)v_i$, or
$(2-r)u_i,v_i$. Both are nonzero.

For $r=1$ two copies of the unit row suffice. For $r=2$, degree
at most three would force both columns to have exactly three
ones and no other nonzero entries. Each of the three possible
nonzero binary rows must occur at least twice. Indeed, choose
$u,v$ to annihilate the other two types separately. This forces
degree at least four, and taking two copies of each type works,
since either nonzero vector annihilates at most one type.
\end{proof}

\begin{corollary}\label{cor:length}
For $r\ge2$, no binary exact lift for all degrees uses only $2r$
output variables. With unrestricted monomials $2r$ variables
suffice, with degree $O(r^2)$ independent of the input degree.
\end{corollary}

\begin{proof}
Both sides of a determining cut need at least $r$ rows. At length
$2r$ this requires every $r$ rows to be independent. Adjoin the
zero vector to the $r$ binary columns. Any two of these $r+1$
vectors have Hamming distance at least $r+1$ by the support
bound above. The sum of distances over unordered pairs is at least
$\binom{r+1}{2}(r+1)$, while each row contributes at most
$(r+1)^2/4$. Thus equality holds, every distance is $r+1$, and
each row has weight $(r+1)/2$. For even $r$ this is impossible.
For odd $r\ge3$, the nonzero form
\[
 x_1+x_2-\frac{2}{r+1}\sum_{i=1}^r x_i
\]
vanishes on the $r+1$ rows on which the first two columns differ,
again impossible.

For the last assertion, take a prime $2r<p<4r$ and reduce the
$2r$ rows $(1,i,\ldots,i^{r-1})$, $1\le i\le2r$, to least
nonnegative residues modulo $p$. Each $r$-row determinant is
nonzero modulo $p$, hence also over $\Q$. This uses the
evaluation construction of~\cite{HV}, with injectivity tested over
$\Q$ so that $p$ may be chosen without regard to input degrees.
\end{proof}

\section{The number of output variables}\label{sec:length}

An intersecting linear code is one in which every two nonzero
words have intersecting supports. We use the standard concatenation
principle for such codes \cite{BSS}, keeping track of the number
of common positions. For a binary matrix it suffices to check
a lower bound on the intersection over $\F_2$ to obtain the
same bound over $\Q$. Indeed, make the two rational vectors
primitive integral vectors separately. Each then has nonzero
reduction, and an odd scalar product is nonzero over $\Q$.

\begin{proposition}\label{pr:conc}
There is a deterministic polynomial-time construction of a binary
matrix with $r$ columns and $a=O(r)$ rows giving an exact lift
in every degree even after deletion of up to $\lfloor a/32\rfloor$
rows.
\end{proposition}

\begin{proof}
Set $h=\lceil\log_2(8r)\rceil$ and $k=\lceil r/h\rceil$. Pad the
input with zeros to $kh$ bits and view the blocks of $h$ bits
as coefficients of a polynomial of degree below $k$ over
$\F_{2^h}$. Evaluate it at $4k$ distinct points. Two nonzero inputs
have simultaneous nonzero values at at least $4k-2(k-1)$ positions.

For the inner binary map take $L=64h$ linear forms on $\F_2^h$.
For two nonzero vectors let $X$ count the forms giving value
one on both. Independent uniform forms give
$\E[2^{-X}]\le(7/8)^L$ since the probability of two ones is
at least $1/4$. Over all pairs, the expected sum of
$2^{L/8-X}$ is less than $4^h 2^{L/8}(7/8)^L<1$. Choose
the forms successively without increasing the conditional
expectation of that sum. Enumerating all pairs and candidate
forms costs polynomial time since $2^h=O(r)$. The expectations
are rational with polynomial bit length. An irreducible polynomial
of degree $h$ for the field representation can likewise be found
by enumeration and trial division.

Every pair of nonzero words of the concatenated map now has
more than $a/16$ common ones, where $a=4kL$. Even after the
stated deletions at least two remain. Apply
Proposition~\ref{pr:two} and the reduction observation above.
\end{proof}

The answer changes if the input has a fixed individual degree
bound $d$. The one-sided requirement that the rows determine
the box $\{0,\ldots,d\}^r$ is a classical detecting-matrix
problem \cite{L}. We need two determining sides in every order.

\begin{proposition}\label{pr:box}
For $r\ge2$ and $d\ge1$, the minimum number of output variables
in a multilinear monomial lift exact on $\{0,\ldots,d\}^r$ is
\[
 \Theta\left(\frac{r\log(d+1)}{\log(rd+1)}\right).
\]
The upper bound holds even with a fixed positive fraction of
the rows deleted arbitrarily.
\end{proposition}

\begin{proof}
Each row has at most $rd+1$ outputs. By Proposition~\ref{pr:two}
each side of a determining cut must distinguish $(d+1)^r$ inputs.
This gives the lower bound with constant two. If $d\ge r$,
Proposition~\ref{pr:conc} suffices for the upper bound.

For $d<r$ take $a=\lceil C r\log(d+1)/\log r\rceil$ independent
uniform binary rows for a sufficiently large absolute $C$. Call
a nonzero difference small if it has at most $\sqrt r$ nonzero
coordinates. There are at most $(2rd+1)^{\lceil\sqrt r\rceil}$
small differences, with logarithm $o(a)$ uniformly for $d<r$.

A row $z$ detects any one nonzero difference $u$ with probability
at least $1/2$, by exposing all but one relevant bit. It detects
any two nonzero differences $u,v$ simultaneously with probability
at least $1/4$. To see this, reduce
$(u\cdot z)(v\cdot z)$ using $z_i^2=z_i$. A shared coordinate gives
a nonzero linear coefficient, and disjoint supports give a nonzero
quadratic coefficient. On fixing all variables outside a monomial
of largest degree, its coefficient remains nonzero. At least one
assignment of the remaining at most two bits works. By binomial
tail bounds and a union bound, with probability tending to one
each small difference is detected on at least $3a/8$ rows and
every two small differences together on at least $a/8$ rows.

For a difference with $k>\sqrt r$ nonzero entries the probability
of a zero is at most $\binom{k}{\lfloor k/2\rfloor}2^{-k}
=O(r^{-1/4})$ by the Littlewood--Offord bound \cite{E}.
Indeed, complementing bits makes the coefficients positive
up to an additive constant, so the solutions form an antichain.
The probability that some such difference has zeros on at
least $a/4$ rows is at most
\[
 (2d+1)^r\,2^a\,(C_0 r^{-1/4})^{a/4}=o(1)
\]
for $C$ large enough. Thus every pair, including a large and
a small difference, is detected simultaneously at least $a/8$
times. This allows deletion of $\lfloor a/16\rfloor$ rows for
large $r$. The finitely many smaller $r$ with $d<r$ are covered
by Proposition~\ref{pr:conc}, enlarging the absolute constant.
\end{proof}

\section{A quantitative bound for simultaneous powers}\label{sec:variance}

The starting point is Korsky's cancellation polynomial and tree
\cite[Lemma~4.1 and proof of Theorem~1.2]{K}. In that tree,
unequal splits of an integer among $K$ children cost a strictly
positive amount of a potential. The cost allowed in the original
argument depends on $K$ by finiteness. For a quantitative bound
there are two difficulties. If only two of $K$ equal entries
change by one, the variance is $2/K$. Also, a potential with
exponentially small curvature at large heights is expensive to
use. We spread a single transfer over many children and use a
quadratic potential up to twice the last height of interest.

\subsection{Uniform variance at a split}

Let $K,b,D,r$ be as in~\eqref{eq:parameters}. Use the following
Laurent polynomial of Korsky, with the common monomial removed:
\begin{equation}\label{eq:cycle}
 W(X)=1+\sum_{i=1}^{K-1} X_{i+1}/X_i+
                 \sum_{\ell=2}^K c_\ell X_1/X_\ell .
\end{equation}
Choose rational $c_\ell$ so that $\CT W^h=0$ for $2\le h\le K$,
where $\CT$ takes the constant term. To recall the recursion,
a product including $X_1/X_\ell$ must include each of the
$\ell-1$ forward ratios across the intervening cuts in order
to have exponent zero. In $h$ factors, no $\ell>h$ contributes
and the term with $\ell=h$ contributes $h!c_h$. This determines
$c_h$ from the previous coefficients, starting with
$c_2=-1/2$ and $c_3=1/3$.

Index $b$ positions by the binary vectors of length $\log_2 b$.
Take $K$ distinct nonconstant characters $\chi_i$ of this group,
with values $\pm1$, and put $L_{vi}=(1+\chi_i(v))/2$.
For instance, take the characters given by the first $K$ nonzero
binary vectors in lexicographic order. Define
\[
 S(Z)=\left(\prod_{v=1}^b Z_v\right)
               W(Z^{L_1},\ldots,Z^{L_K}),
\]
where $L_i$ denotes the $i$th column of $L$. The differences of
columns have entries in $\{-1,0,1\}$ and sum zero, so $S$ is
an ordinary homogeneous polynomial of degree $b$ with individual
degree at most two.

\begin{lemma}\label{lem:split}
If $\beta$ occurs in $S^h$ for an integer $h\ge0$, its entries
lie in $[0,2h]$ and have mean $h$. For $2\le h\le K$,
\begin{equation}\label{eq:var}
 b^{-1}\sum_v(\beta_v-h)^2\ge\tfrac12 .
\end{equation}
The coefficient of $Z_1\cdots Z_b$ in $S$ is one.
\end{lemma}

\begin{proof}
Each exponent $\delta$ in $W^h$ has sum zero. Hence
$L\delta=\frac12\sum_i\delta_i\chi_i$ and orthogonality gives
\[
 b^{-1}\|L\delta\|_2^2=\tfrac14\sum_i\delta_i^2.
\]
In particular the exponent map $\delta\mapsto h\1+L\delta$
is injective on that hyperplane. The constant term of $W$ is
one, while for $2\le h\le K$ the exponent $\delta=0$ is absent
from $W^h$. A nonzero integral vector of sum zero has squared
norm at least two. This proves~\eqref{eq:var}, and the remaining
bounds follow from the degrees of $S$.
\end{proof}

\subsection{The tree and a capped quadratic}

Take a complete $b$-ary tree with levels $0,\ldots,D-1$.
Give every vertex $v$ a variable $Y_v$. As in~\cite{K},
set $A_v=Y_v$ at the leaves and
\[
 A_v=Y_v S(A_{v_1},\ldots,A_{v_b})
\]
at an internal vertex with children $v_i$. Write $A$ for the
polynomial at the root. In a monomial $\prod_v Y_v^{h_v}$ of
$A^j$, the root has label $j$ and the child labels give a
monomial of $S^{h_v}$. In fact the coefficient is the product
of the corresponding local coefficients. This follows inductively
because the powers of the children are recorded in their own
variables and their descendant variables are disjoint. In $A$,
the all-one labeling therefore has coefficient one.

Fix such a monomial of $A^j$ and follow a uniform random path
from the root to a leaf. The successive labels $H_t$ form a
nonnegative martingale of mean $j$. Define
\[
 \phi(x)=
 \begin{cases}
  4Kx-x^2,&0\le x\le2K,\\
  4K^2,&x>2K.
 \end{cases}
\]
This function is concave and nonnegative. At a vertex of label
$h\in[2,K]$, all the children lie in the quadratic range. Thus
the drop in conditional expectation is exactly the variance in
Lemma~\ref{lem:split}. At every other vertex it is nonnegative
by concavity. Summing and allowing the last level separately,
we get
\begin{equation}\label{eq:occupation}
 \sum_{t=0}^{D-1}\Prob(2\le H_t\le K)
 \le 2\phi(j)+1\le 8Kj+1.
\end{equation}
Also $\Prob(H_t>K)\le j/K$ at each level.

Give each vertex at level $t$ a disjoint group of $b^{D-1-t}$
new variables. Each level receives $b^{D-1}$ variables, so their
total number is $r$. Replace $Y_v$ in $A$ by the product of the
squares of the variables in its group, then divide by
$Z_1\cdots Z_r$. Denote this Laurent polynomial by $R$.

\begin{proposition}\label{pr:laurent}
The coefficient of $Z_1\cdots Z_r$ in $R$ is one. Every exponent
$e$ in $R^j$, $j\ge1$, satisfies
\[
 \sum_i e_i=jr,\qquad -j\le e_i\le j(2^D-1).
\]
For $j\ge2$ at most $10jr/K$ of its coordinates are positive.
\end{proposition}

\begin{proof}
The labeling is recovered from the exponent $2h_v-j$ on each
group. At level $t$ the labels sum to $jb^t$, and are at most
$2^t j$. This proves the first assertions. A positive coordinate
requires $h_v\ge2$ when $j\ge2$. By the equal weight of the
levels, its fraction is at most
\[
 \frac{8Kj+1}{D}+\frac jK\le\frac{10j}{K}
\]
by~\eqref{eq:occupation}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dense}]
We use Korsky's digit substitution \cite[Lemma~2.1]{K} in its
stated form. If the Laurent polynomial contains the all-one
exponent and has absolute exponents bounded by $M$, let $s_j$
be the largest number of positive coordinates in any exponent of
its $j$th power. For $d\ge(4Mr^2)^r$ the lemma gives a single
dense integer polynomial $f_d$ of degree $d$ satisfying
\[
 \log\tsp(f_d^j)\le (s_j/r)\log d+O_j(r\log(2M)).
\]
Apply it for $j=2,3$ with $M=2^D$ and
$K=\lfloor c_0\sqrt{\log\log d/\log\log\log d}\rfloor$.
For sufficiently small fixed $c_0>0$ we have
$r\le(\log d)^{1/2}$ by~\eqref{eq:parameters}. Hence
$r\log(4Mr^2)=o((\log d)/K)$, which both checks the degree
condition and absorbs the error. Proposition~\ref{pr:laurent}
gives $\log\tsp(f_d^j)=O((\log d)/K)$ for these two powers.
For $j\ge2$ write $j=2a+3c$ with nonnegative integers $a,c$
and use $\tsp(f_d^j)\le\tsp(f_d^2)^a\tsp(f_d^3)^c$.
\end{proof}

\section{A box of equal coefficients}\label{sec:sim}

For the multivariate separation it is useful to have a whole box
of coefficients that survive any choice of some of their indices.
For $q=2^K$ put
\[
 U(X)=1-X^q,\quad B(X)=1+X+\cdots+X^{q-1},\quad
 F(\mathbf X)=\prod_{i=1}^r U(X_i)\,\cdot
              R\big(B(X_1),\ldots,B(X_r)\big).
\]
Here a single factor of $U$ per coordinate suffices. The small
negative exponents and the fixed sum in Proposition~\ref{pr:laurent}
will remove the dependence of the sparsity estimate on $2^D$.
For instance at $q=8$ the three factors $UB^{-1},U,UB$
are $1-X$, $1-X^8$ and
$1+\cdots+X^7-X^8-\cdots-X^{15}$, respectively.
Examining degrees $2$ through $7$ keeps only the third.

\begin{proposition}\label{pr:boxpower}
The polynomial $F$ has individual degree at most $d_0=2^{D+K}$
and coefficient one on the whole box $\{2,\ldots,q-1\}^r$.
For each $j\ge2$ we have $\tsp(F^j)\le\exp(Cjr)$ for an absolute
constant $C$.
\end{proposition}

\begin{proof}
In a term of $F^j$ arising from $e$ in $R^j$, a coordinate with
$e_i\le0$ contributes
\begin{equation}\label{eq:easycoord}
 U(X_i)^j B(X_i)^{e_i}
   = U(X_i)^{j+e_i}(1-X_i)^{-e_i}.
\end{equation}
Thus all exponents are nonnegative, and for $j=1$ the degree
bound follows from $e_i\le 2^D-1$. In $R$ every exponent other
than $\1$ has some $e_i\le0$, since the sum is $r$. At that
coordinate the factor in~\eqref{eq:easycoord} is $1-X_i^q$ or
$1-X_i$. Neither contributes in degrees $2,\ldots,q-1$.
The all-one exponent contributes the product of the $U(X_i)B(X_i)$,
with coefficient one throughout the asserted box.

For $j\ge2$ there are at most $\binom{2jr+r-1}{r-1}$ possible
exponents $e$, by counting nonnegative vectors $(e_i+j)_i$
of sum $2jr$. Each nonpositive coordinate costs at most
$(j+1)^2$ terms by~\eqref{eq:easycoord}. Each positive coordinate
costs at most $q(j+e_i+1)$ by degree. There are at most $10jr/K$
positive coordinates. The arithmetic--geometric mean inequality
now gives
\[
 \tsp(F^j)
 \le \binom{2jr+r-1}{r-1}
     (j+1)^{2r}(2j+1)^r\,q^{10jr/K}
 \le \exp(Cjr).
\]
In particular the largest positive exponent need not be used as
a bound at every coordinate.
\end{proof}

\begin{lemma}\label{lem:enumerate}
A positive integer $L_0$ can be chosen so that $L_0F$ has
integer coefficients and a circuit of size polynomial in $r$ and
$2^K$. For fixed $j\ge2$, the sparse list of $(L_0F)^j$ can be
produced in $\exp(O_j(r))$ bit operations.
\end{lemma}

\begin{proof}
Let $B_0$ be a common denominator of the coefficients of $W$.
It may be computed directly from~\eqref{eq:cycle}. At step $h$
one can take $h!$ times the $h$th power of the preceding common
denominator. The largest absolute coefficient, increased to at
least one, grows to at most $(2K)^h$ times its preceding $h$th
power. Consequently both bit lengths are $\exp(O(K\log K))$,
which is polynomial in $r$. There are at most $(2K)^K$ ordered
choices to consider in any one step. The sum of the internal
labels is $jN$, where $N=\sum_{t=0}^{D-2}b^t$, so
$L_0=B_0^N$ suffices. For a division-free circuit, write
$F=\prod_i(1-X_i)\, A(Y_v=\prod_{i\ \mathrm{at}\ v}B(X_i)^2)$.
Replacing every occurrence of $S$ by $B_0 S$ multiplies this
expression by $L_0$ by homogeneity.

For the sparse list, precompute the local powers of $B_0S$ up
to $j2^D$ by multiplication. At exponent $h$ there are at most
$\binom{bh+b-1}{b-1}$ monomials, with logarithm $O_j(bD)$ in
this range. Traverse the tree from the root, branching only on
a nonzero local coefficient. Every partial choice extends to a
complete labeling since $S^h$ is nonzero. Different completed
labelings have different shifted exponent vectors of sum $2jr$,
so the number of completed choices is $\exp(O_j(r))$. Multiplying
by the number of vertices bounds the number of partial choices.
For each completion, expand the univariate factors using
\eqref{eq:easycoord} when necessary. Use their univariate lists
before forming products across coordinates, as in the proof of
Proposition~\ref{pr:boxpower}.

Finally the sum of the absolute values of the coefficients of a
local power is at most $\|B_0 S\|_1^h$, where $\|\cdot\|_1$ is
the coefficient one-norm. The local products therefore cost at
most $\|B_0 S\|_1^{jN}$ in that norm. For the univariate factors,
$\sum_{e_i>0}e_i\le2jr$ gives the additional bound
$2^{jr}q^{2jr}$. These estimates and the number of completions
bound intermediate bit lengths by a polynomial in $r$ for fixed
$j$, proving the claim.
\end{proof}

\section{Several orders and small individual degree}\label{sec:many}

The problem with several orders is that their high-rank cuts
may differ. We choose two smaller sets that are separated in
all the orders. The price of this step is a factor $2^t$ in the
number of rows available on each side. We recover most of the
individual input indices from either small set, then fix the
unrecovered ones inside the box of Proposition~\ref{pr:boxpower}.

\begin{lemma}\label{lem:separate}
For $t\ge1$ orders of a set of size $a$ there are disjoint
sets $P,Q$ of size $\lfloor a/2^t\rfloor$ such that in each
order either $P$ entirely precedes $Q$ or $Q$ entirely precedes
$P$.
\end{lemma}

\begin{proof}
Start with the first and last $\lfloor a/2\rfloor$ positions
in the first order. In a new order, of two sets of size $l$
take the one whose $\lfloor l/2\rfloor$th occurrence comes
first. Keep that many earliest elements of it and that many
latest elements of the other set. This preserves all previous
separations. When the required final size is zero there is
nothing to show.
\end{proof}

If one applies a scalar linear functional separately in each
variable outside $P\cup Q$, a univariate matrix in a program
is replaced by a constant matrix. This includes coefficient
extraction and specialization. In the resulting coefficient
matrix across $P:Q$, each program has rank at most its width
by a cut between the sets. Reversing the two sides just transposes
the matrix. Subadditivity therefore bounds this rank by the
sum of widths.

\begin{lemma}\label{lem:weighted}
Let $m,t\ge1$, $s=16(t+2)$ and $L=2^{t+4}$. Form the list of
$(mL)^s$ rows
\begin{equation}\label{eq:rows}
 a=\sum_{\nu=1}^{s} b_\nu e_{i_\nu},\qquad
 i_\nu\in[m],\quad b_\nu\in[L],
\end{equation}
with all ordered choices and repetitions, where $e_i$ are the
coordinate unit vectors of $\Q^m$. The span of any fraction
at least $2^{-t-2}$ of the list contains all but fewer than
$m/8$ of the coordinate unit vectors.
\end{lemma}

\begin{proof}
For a vector $u$ supported on at least $m/8$ indices, a uniform
row has
\[
 \Prob(a\cdot u=0)\le(7/8)^s+1/L<2^{-t-2}.
\]
If any selected index hits the support, expose all the weights
except one at such an index. At most one remaining weight works.
Thus every vector orthogonal to the chosen rows has support
smaller than $m/8$. The union of these supports has the same
bound. In fact a rational linear combination of a basis can be
chosen nonzero at all indices where at least one basis vector is
nonzero, by avoiding finitely many proper hyperplanes. Outside
the union the coordinate vector lies in the row span.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Put $p=\lfloor(\log_2 n)/r\rfloor$, $m=pr$ and $t=K^2$.
Then $(\log_2 n)/2\le m\le\log_2 n$. Take the product $H$ of
$p$ copies of $L_0F$ in disjoint variables. Its coefficients
are nonzero on the entire box $\{2,\ldots,q-1\}^m$.
We have $\ind(H)\le d_0$ and $\tsp(H^j)\le\exp(Cjm)$ for
$j\ge2$. In the next construction $H_\alpha$ denotes a
coefficient of $H$.

Use the list~\eqref{eq:rows} and, separately, one unit row per
input coordinate as a marker. For each row $a$ introduce two
variables $z_a,w_a$, with separate variables for repeated rows,
and encode a term of exponent $\alpha$ by the product of factors
\begin{equation}\label{eq:mirror}
 z_a^{a\cdot\alpha}w_a^{d_0\|a\|_1-a\cdot\alpha}.
\end{equation}
Sum these products with coefficients $H_\alpha$. Every row
contributes the same degree on every term. Distinct exponents
remain distinct by the markers, and every variable varies on
the box.

To reach exactly $n$ variables, observe that
\[
 \log((mL)^s) = O(K^2(\log\log n+K^2)) = o(\log n)
\]
uniformly in the stated range. Repeat the whole list as many times as possible with
its pairs of variables after reserving the $m$ marker pairs.
Fill any remaining pairs with copies of the first unit row.
If one more variable is needed, replace a filler or marker
pair by three variables of exponents $a\cdot\alpha$,
$a\cdot\alpha$, $2(d_0\|a\|_1-a\cdot\alpha)$. Retain the
first positive variable as marker in the latter case.
The number $a_0$ of positive positions from complete lists
is then $(1/2-o(1))n$. The resulting polynomial $g$ has
individual degree at most $2d_0sL\le2^{5K^2}$.
Its $j$th power is encoded from $H^j$ by the same rule with
$d_0$ in~\eqref{eq:mirror} replaced by $jd_0$, including the
adjustment for a triple. This follows by adding exponents.
Thus $\tsp(g^j)=\tsp(H^j)$, and the sparse list claim follows
from Lemma~\ref{lem:enumerate}, since $m\le\log_2 n$.

Now take any $t$ orders, repeating an order if necessary, and
apply Lemma~\ref{lem:separate} to those $a_0$ positive positions.
Each of $P,Q$ contains a fraction at least $2^{-t-2}$ of this
repeated list. Lemma~\ref{lem:weighted} applies unchanged to
uniform repetitions, so there are at least $3m/4$ indices $i$ for which $e_i$
lies in both row spans. Let $I$ be this set of indices. For every $i\notin I$
extract the coefficient of degree two in the corresponding
positive marker. Set all remaining variables outside $P\cup Q$
to one. The surviving exponent vectors have $\alpha_i=2$ off
$I$. On this slice the $P$-exponents determine the entire vector
$\alpha$, and so do the $Q$-exponents. The coefficient matrix
has distinct rows and columns for all surviving terms and rank
at least
\[
 (q-2)^{|I|}\ge (2^K-2)^{3m/4}\ge n^{\Omega(K)} .
\]
The rank bound after Lemma~\ref{lem:separate} finishes the proof.
\end{proof}

\section{A prescribed power and many summands}\label{sec:one}

For this section we use the one-power construction of
Korsky~\cite[Section~3]{K}. The additional step is to realize
a weighted polynomial evaluation tensor inside the root, by
linear maps applied separately to the output variables. This
allows the rank and imbalance argument for sums of ordered
programs \cite[Sections~2 and~3]{CKSS} to be used despite the
sparsity of the prescribed power.

\subsection{Projection to a full-rank tensor}

Fix $k\ge2$, let $l=\lfloor\sqrt{\log_2 n}\rfloor$ and choose a prime
$n<Q<2n$. In the notation of~\cite[Section~3]{K}, put
\[
 N=(k+1)^{l-1},\quad M=2klN,\quad
 p(T)=\sum_{m=0}^N\binom{1/k}{m}T^m,\qquad
 R_*=\prod_{i=1}^l Z_i^{-1}p\left(Z_i^2\prod_{u>i}Z_u^{-2k}\right).
\]
We recall the three properties needed here. The absolute exponents
in $R_*$ are at most $M$. To obtain the all-one exponent the
successive choices of $m$ must be $(k+1)^{i-1}$, giving a
nonzero coefficient. Finally, $p(T)^k$ agrees with $1+T$
through degree $N$. A positive coordinate in $R_*^k$ therefore
requires a choice at least $N+1$ in its own factor. Indeed, the $i$th exponent, for choices $h_i$ from $p^k$,
is $2h_i-k-2k\sum_{v<i}h_v$. All later coordinates are then
at most $2kN-k-2k(N+1)<0$.

Introduce variables $X_i,Y_i$ and form
\[
 J(\mathbf X,\mathbf Y)=
 \prod_{i=1}^l\big((1-X_i^Q)^M Y_i^M\big)\,\cdot
 R_*\left(\frac{Y_1}{1-X_1},\ldots,\frac{Y_l}{1-X_l}\right).
\]
This is an ordinary polynomial since $1-X_i$ divides $1-X_i^Q$.
In $J^k$ each Laurent exponent $e$ gives in coordinate $i$ the
factor
\[
 Y_i^{kM+e_i}(1-X_i^Q)^{kM}(1-X_i)^{-e_i}.
\]
For $e_i\le0$ it has at most $(kM+1)^2$ terms. For the at most
one positive coordinate it has at most $kMQ+1$ terms. Counting
also the at most $(2kM+1)^l$ choices of $e$ gives
\begin{equation}\label{eq:fixedsize}
 \tsp(J^k)\le Q(2kM+1)^{O(l)}=n^{O_k(1)} .
\end{equation}
Taking the coefficient of $\prod_iY_i^{M+1}$ in $J$ leaves a
nonzero multiple of
\begin{equation}\label{eq:product}
 \prod_{i=1}^l (1-X_i^Q)^{M-1}
                       (1+X_i+\cdots+X_i^{Q-1}).
\end{equation}

Use $a=n-l-1$ new variables $z_v$ and substitute
\[
 X_i=\prod_{v=1}^a z_v^{A_{vi}},\qquad
 A_{vi}=v^{i-1}\bmod Q\quad(0\le A_{vi}<Q).
\]
Retain the $Y_i$. Clear scalar denominators and homogenize with
one variable to degree $lM(aQ^2+2)+1$, obtaining $G$. The
specified degree exceeds the degree after substitution. Neither
operation increases the bound~\eqref{eq:fixedsize} for the power.
For explicitness one can clear the denominators in each $p$
by $k^N N!$ before the product. The binomial coefficients after
clearing have $O_k(N\log(2N))$ bits. Expanding the $l$ individual
copies of $p^k$ takes at most $(kN+1)^l$ combinations. Expand
the at most one long univariate factor by exact polynomial
division or by multiplying the geometric sum the required number
of times. The degrees, all coefficient bit lengths and the number
of operations are polynomial in $n$ for fixed $k$. For the bit
bound, the sum of absolute coefficients grows by at most a factor
$(2Q)^{O(klM)}$ in expanding the univariate factors. The prime
can be found by trial division.

For the first bound of Theorem~\ref{thm:onesum} apply
Lemma~\ref{lem:separate} to the orders restricted to the $a$
positions. With $t=\lfloor\log_2(n/(2\sqrt{\log_2 n}))\rfloor$,
both sets have size at least $l$ for large $n$. Extract the
specified marker coefficient and set the homogenizing variable
and all unused $z_v$ to one. Any $l$ rows determine the exponent
vector over $\Q$ by the Vandermonde determinant modulo $Q$.
Thus the rank is at least $Q^l$ by the first $Q$ coefficients
of each factor of~\eqref{eq:product}.

For the second bound, keep just the first $2l$ positions $z_v$
and specialize the other positions as before. Apply in each
kept variable the linear map
\begin{equation}\label{eq:localmap}
 z_v^h\longmapsto 2^h e_{h\bmod Q}
\end{equation}
to the space with basis indexed by $\Z/Q\Z$. To compute the
image, equip each such space with the group algebra product
$e_u e_v=e_{u+v}$. The map is then multiplicative. The image
of $X_i$ is $c_i e_{A_i}$ with
$c_i=2^{\sum_{v=1}^{2l} A_{vi}}>1$ and $A_i$ the restricted
column modulo $Q$. In particular $1-X_i^Q$ maps to the nonzero
scalar $1-c_i^Q$. The weights in~\eqref{eq:localmap} are
essential here, since plain reduction of exponents would kill
the product. Up to a nonzero scalar we obtain the tensor
\begin{equation}\label{eq:tensor}
 \sum_{u\in\{0,\ldots,Q-1\}^{l}}\left(\prod_i c_i^{u_i}\right)
           e_{(Au)_1}\otimes\cdots\otimes e_{(Au)_{2l}},
 \qquad Au\text{ taken modulo }Q.
\end{equation}
In every partition into $l$ positions on each side, both
projections of $Au$ are bijective. The coefficient matrix is
a weighted permutation matrix of rank $Q^l$. This is the
evaluation pattern of~\cite[Claim~3.3]{CKSS}, here over a
prime alphabet and with nonzero weights.

\subsection{One imbalanced prefix per order}

We include the short probability estimate needed for the range
of summands in the theorem. In any balanced coloring of $2l$
positions red and blue, suppose some prefix in a program order
has $a'$ red and $b'$ blue positions. After the local linear
maps the rank across the color cut of a width-$w$ program is
at most
\[
 w Q^{\min(a',b')+\min(l-a',l-b')}=wQ^{l-|a'-b'|}.
\]
Indeed, cutting the product at this prefix writes the tensor as
a sum of $w$ products on disjoint positions. Each rank is at
most the smaller of the two dimensions, and ranks multiply
on a tensor product. This uses no restriction on the degrees of
the summands.

Take balanced colors uniformly, and set $h=\lfloor l^{1/4}\rfloor$.
In a given order the probability that all prefix imbalances have
absolute value below $h$ is at most
\[
 (2l+1)\,2^{-\lfloor 2l/(16h^2)\rfloor}.
\]
Indeed, first use independent fair signs. In any block of
$16h^2$ steps, conditional on the starting value, at most $h$
end values of the correct parity are strictly between $-h$ and
$h$. Each has probability at most $1/\sqrt{8h^2+1}$ by the
central binomial bound
$4^{-m}\binom{2m}{m}\le1/\sqrt{m+1}$. Thus each full block
costs a factor less than $1/2$. Conditioning on total zero
costs at most $2l+1$.

For $c>0$ sufficiently small the union bound now provides one
balanced coloring with a prefix of absolute imbalance at least
$h$ for each of the $\lfloor\exp(c(\log n)^{1/4})\rfloor$
orders. Comparing the rank of~\eqref{eq:tensor} with the sum
of program ranks gives total width at least $Q^h$. This proves
Theorem~\ref{thm:onesum}.

\section*{Verification}

The accompanying \texttt{verify.py} gives small exact checks of
the row constructions, the cancellation and variance identities,
the equal-coefficient box, and the weighted projection. The
proofs for arbitrary parameters are given above.

\clearpage
\section*{Acknowledgment}

I asked that recent proofs be studied for methods that could be
used on open problems outside their original setting. In this
project the point of contact is the transfer from sparse powers
to ordered computation. I thank Astra, an AI assistant from OpenAI,
for identifying the questions, developing the arguments, carrying
out the checks, and drafting the text and the verification program.


\begin{thebibliography}{9}
\setlength{\itemsep}{1bp}\raggedright

\bibitem{A}
R. Andrews, J. Armand, P. Dwivedi, M. R. D. Hansen, N. Limaye,
S. Srinivasan and S. Tavenas,
\href{https://doi.org/10.4230/LIPIcs.ITCS.2026.9}{On closure
properties of read-once oblivious algebraic branching programs},
\emph{ITCS 2026}, LIPIcs \textbf{362} (2026), 9:1--9:21.

\bibitem{BSS}
M. Borello, W. Schmid and M. Scotti,
\href{https://arxiv.org/abs/2406.04034}{The geometry of
intersecting codes and applications to additive combinatorics
and factorization theory}, arXiv:2406.04034.

\bibitem{CKSS}
P. Chatterjee, D. Kush, S. Saraf and A. Shpilka,
\href{https://doi.org/10.4230/LIPIcs.CCC.2024.20}{Lower bounds
for set-multilinear branching programs},
\emph{CCC 2024}, LIPIcs \textbf{300} (2024), 20:1--20:20.

\bibitem{E}
P. Erdős,
\href{https://doi.org/10.1090/S0002-9904-1945-08454-7}{On a
lemma of Littlewood and Offord},
\emph{Bull. Amer. Math. Soc.} \textbf{51} (1945), 898--902.

\bibitem{HV}
I. Hu and D. van Melkebeek,
\href{https://doi.org/10.4230/LIPIcs.APPROX/RANDOM.2026.64}{Lifting
polynomial complexity measures using error-correcting codes},
\emph{APPROX/RANDOM 2026}, LIPIcs \textbf{392} (2026), 64:1--64:10.

\bibitem{K}
S. Korsky,
\href{https://hexagonmath.org/2612.01645v1}{Subpolynomial bounds
for powers of dense polynomials}, Hexagon 2612.01645v1,
13 December 2026.

\bibitem{L}
B. Lindström,
\href{https://doi.org/10.4153/CMB-1965-034-2}{On a combinatorial
problem in number theory},
\emph{Canad. Math. Bull.} \textbf{8} (1965), 477--490.
\end{thebibliography}
\end{document}